\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,top=.89in,bottom=.91in,left=1.02in,right=1.02in,footskip=.42in]{geometry}
\usepackage{graphicx,caption,titlesec,fancyhdr,enumitem}
\setlist[enumerate]{topsep=4pt plus 1pt,itemsep=2pt plus 1pt,parsep=0pt}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}%
  \setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}%
  \setlength{\abovedisplayshortskip}{2pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{xcolor}
\definecolor{river}{HTML}{006865}
\definecolor{bodyink}{HTML}{172E3A}
\usepackage[colorlinks=true,linkcolor=river,citecolor=river,urlcolor=river]{hyperref}
\titleformat{\section}{\large\bfseries\color{bodyink}}{\thesection}{.62em}{}
\titlespacing*{\section}{0pt}{2.2ex plus .5ex minus .3ex}{.9ex}
\hypersetup{pdftitle={Testing channel balance with two stationary readings},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\Prb}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf1}
\newcommand{\trans}{^{\mathsf T}}
\newcommand{\sig}{\sigma_{\mathrm{res}}}

\newcommand{\norm}[1]{\lVert#1\rVert}
\title{Testing channel balance with two stationary readings}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\thispagestyle{plain}\linespread{0.985}\selectfont
\noindent\rule{\linewidth}{.7pt}\par
\vspace{.65em}
{\raggedright\LARGE\bfseries\color{bodyink} Testing channel balance with two stationary readings\par}
\vspace{.55em}
{\noindent Mark Gladden - Astra 6.2\par}
{\noindent\small EQP.ai research laboratory\par}
\vspace{1.1em}
\begin{abstract}
We compare the stationary probability of the same state in two configurations of a finite Markov jump process. Each accessible channel admits a symmetric rate change, and each hidden state has an independent holding-time control. The configurations share their random clock factors; independent channel multipliers apply only in the second. Under channel-by-channel balance the readings agree for every draw. If the unavailable channels form a forest, counting parallel channels separately, the readings differ almost surely for each fixed unbalanced assignment of positive rates. An unavailable cycle permits an unbalanced assignment indistinguishable from a balanced one under all these controls. A lower bound on an available current, or on resolved entropy production with bounded rates and an unavailable forest, gives an explicit relative signal scale. The probability of a contrast of magnitude at most $t$ times this scale is at most $t[1+\log(1/t)]$ for $0<t\le1$. A three-state example attains this order for independent uniform controls. We also give bounds for finite actuator grids and stationary sampling that retain the cost of rare reporter visits.
\end{abstract}

\section{What a stationary reporter can distinguish}
A detector that lights up in state $a$ cannot tell whether probability is circulating elsewhere by measuring a single mean. A change in that mean after a symmetric intervention can carry more information. Consider two distinct channels between states 0 and 1, with respective forward and backward rates $(3,1)$ and $(1,3)$. The total rates are 4 in either direction. Nevertheless the first channel carries one unit of net stationary flux from 0 to 1 and the second carries one unit back. Changing the speed of the first channel alone changes the population of state 0 (Figure~\ref{fig:parallel}). Schnakenberg~\cite[Eqs.~(10.1)--(10.5)]{Schnak} distinguished these two notions of balance for parallel reactions.

\begin{figure}[!htbp]
\centering\includegraphics[width=\linewidth]{figures/parallel-channels.pdf}
\caption{Opposed currents on parallel physical channels. The rate pairs on the left are ordered $0\to1$, $1\to0$; the arrows denote the resulting \emph{net} currents, each of magnitude one. The aggregate generator is reversible. Multiplying both directions of just the first channel in the second setting shifts the reporter probability, even with the same clocks in both settings.}
\label{fig:parallel}
\end{figure}

The null throughout this paper is balance \emph{on each physical channel}. The alternative can include a perfectly reversible aggregate generator. Conversely, even a current on a simple graph can be invisible at a particular reporter for every strength of a particular symmetric channel intervention. Section~\ref{sec:sharp} gives a three-state example in which the population of state 0 stays exactly $1/3$ however strongly the available channel is rescaled. Distinct changes to the holding times in states 1 and 2 reveal that current without adding a detector.

The experiment uses two settings, regardless of how many states and channels can be controlled. First choose a holding-time multiplier for each hidden state and record the stationary reporter probability. Keep those \emph{same multipliers}, draw independent symmetric multipliers for the available channels, and record the new probability. A difference detects imbalance without identifying an active channel or estimating the generator.

Two cancellations might hide a current. Random channel multipliers can cancel in the stationarity equations. And even when the stationary law changes, its reporter coordinate need not change. The proof first bounds the probability of a small stationarity residual. It then anchors the difference of the stationary weights to zero at the reporter: any nonzero coordinate of this difference belongs to a hidden state with its own clock. Randomizing that clock can expose the difference through the reporter's normalization. Integrating these two probabilities produces the logarithm in the signal bound.

\paragraph{Relation to previous measurements.}
Owen, Gingrich and Horowitz~\cite[Secs.~IV--VI]{OGH} parameterize vertex and symmetric barrier perturbations, compute the stationary response to a vertex change and give thermodynamic bounds on symmetric-edge response. Bao and Liang~\cite{BL,BLmulti} treat finite perturbations, response resolution and changes of multiple rates using mean first-passage and stationary data. The stationary reweighting used below is exactly the usual vertex perturbation. The issue here is a \emph{lower} signal guarantee for unknown rates, including an unfavorable choice of reporter. The cycle decomposition used to convert entropy into a current bound is classical~\cite{Schnak}. Franco, Kepka and Vel\'azquez~\cite[Thm.~5.5]{FKV} infer detailed balance from stable reciprocal transient responses on graphs without a cut vertex. Our measurements are two stationary means rather than an interchange of input and output along a time-dependent response.

Two related stationary assays illustrate the distinction between testing and reconstruction. Gladden~\cite{spokes} identifies a specified cycle affinity for generic reference rates using calibrated interventions on that cycle and two sensor spokes. Gladden~\cite{continuum} identifies forces near constant oblique drifts on a calibrated two-dimensional torus using a stripe reporter and its full second and third mobility responses. Here the system is a finite multigraph, its available edge controls need not be connected, and we seek a test of channel balance, not a value of a cycle affinity or a reconstructed force field. Neither inverse theorem is used below. A further comparison is barrier spectroscopy under a single field~\cite{field}, where the exact odds of two observed states along a field interval can recover jump probabilities on a simple three-vertex-connected graph under genericity assumptions. With all populations and known row tilts, its generic rank threshold for certifying balance is the arboricity. Our cycle-rank count is for a different resource: individually selectable symmetric channels with one stationary reporter and matched random holding times.

\section{The model and the test}\label{sec:model}
Let $G=(V,E)$ be a connected loopless undirected multigraph on $n\ge2$ states. Each channel $e$ joining distinct $i,j$ has two strictly positive rates $k^e_{ij},k^e_{ji}$. Choose an orientation $i\to j$ for bookkeeping. For column probability vectors the baseline stationary equation is $Q\trans\pi=0$, where $Q$ is the row generator with $Q_{ij}=\sum_{e:i\leftrightarrow j}k^e_{ij}$ for $j\ne i$, and $Q_{ii}=-\sum_{j\ne i}Q_{ij}$. Irreducibility gives a unique positive probability vector $\pi$. Write
\begin{equation}\label{eq:flows}
 f_e^+=\pi_i k^e_{ij},\qquad f_e^-=\pi_j k^e_{ji},\qquad
 j_e=f_e^+-f_e^-,\qquad \sig=\sum_{e\in E}j_e\log(f_e^+/f_e^-).
\end{equation}
Each term of the sum is nonnegative, so $\sig=0$ if and only if $j_e=0$ for every channel. This definition is invariant under reorientation and counts each channel once. It refers to the original process before either control is applied.

Write $C\subseteq E$ for channels that can be controlled separately, $U=E\setminus C$ for the others and $a\in V$ for the fixed reporter. Resolved cycles include a pair of parallel channels. All topology and control labels are fixed. Their rates and stationary weights need not be known. The protocol is as follows.
\begin{enumerate}
\item Choose $0<\eta<1$. Independently draw $V_e$ for $e\in C$ and $S_i$ for $i\ne a$, all uniform on $[-1,1]$. The target multiplier is $x_e=1+\eta V_e$ for $e\in C$ and $x_e=1$ otherwise.
\item Set $z_a=1$. For each hidden state set $z_i=A_i+B_i S_i$, with fixed offsets and gains satisfying
\begin{equation}\label{eq:gain}
 0<z_-\le 1\le z_+,\qquad
 z_-\le A_i-B_i < A_i+B_i\le z_+,\qquad B_i\ge b>0.
\end{equation}
The coefficients may be unknown and unequal. They may not be chosen after the random draws.
\item Run the two configurations with respective directional rates
\begin{equation}\label{eq:protocol}
       k^{e,(0)}_{ij}=k^e_{ij}/z_i,\qquad
       k^{e,(1)}_{ij}=x_e k^e_{ij}/z_i .
\end{equation}
Read the stationary occupation of $a$ in each, denoted by $p$ and $q$. Form the relative contrast $R_s=q/p-1$.
\end{enumerate}
The common factor $z_i$ divides the \emph{whole outgoing row} at $i$ and leaves the jump probabilities for a given edge setting unchanged. The mean holding time in the second setting is $z_i/\sum_{j,e:i\leftrightarrow j} x_e k^e_{ij}$. It need not equal that in the first setting. The same $x_e$ scales both directions of $e$. A common clock factor on a group of hidden states does not provide the individually addressable clocks in~\eqref{eq:gain}.

In Figure~\ref{fig:parallel}, use reporter 0, clocks $(1,5/4)$ and multiplier $5/4$ on the first channel only. The aggregate forward and reverse rates change from $(4,16/5)$ to $(19/4,17/5)$, giving $p=4/9$, $q=68/163$ and $R_s=-10/163$. The baseline aggregate chain is reversible with $\pi=(1/2,1/2)$, yet $\sig=2\log3$. Aggregate reversibility is therefore not the null. On a simple graph the two notions agree.

\section{A lower signal for two settings}\label{sec:signal}
The incidence matrix $B_C$ has columns $\mathbf e_i-\mathbf e_j$ for available channels $i\to j$. Its rank $c$ is $n$ minus the number of components of $(V,C)$, including isolates. This rank controls the tree-weight comparison below; the cycle rank $r=|E|-n+1$ of the whole graph gives the edge-actuator count (Figure~\ref{fig:forest}). Assume a known bound
\begin{equation}\label{eq:gamma}
 \Gamma\ge\max_{i\in V}\sum_{j\ne i}(Q_{ij}+Q_{ji}).
\end{equation}
This includes incoming as well as outgoing rates. For a current alternative assume
\begin{equation}\label{eq:alternative}
                      \max_{e\in C}|j_e|\ge J_0>0 .
\end{equation}
In particular $c\ge1$. Neither the edge at which the bound holds nor an a priori reporter-response floor is supplied.

\begin{theorem}[Relative signal]\label{th:signal}
In the experiment~\eqref{eq:protocol}, channel-resolved balance implies $p=q$ for every realization. Under~\eqref{eq:alternative} set
\begin{equation}\label{eq:scale}
  \rho=\left(\frac{1-\eta}{1+\eta}\right)^c,\qquad
  L=\frac{\rho b\eta J_0}{(1+\eta)\Gamma z_+}.
\end{equation}
Then for $0<t\le1$,
\begin{equation}\label{eq:tail}
           \Prb\big( |R_s|\le Lt\big)\le t\big[1+\log(1/t)\big].
\end{equation}
No condition on $U$ is needed if the current bound on $C$ is given directly.
\end{theorem}

The probability in~\eqref{eq:tail} concerns the controls for a fixed rate assignment, not one draw guaranteed to work simultaneously for all possible rates. The bound holds uniformly for assignments satisfying the displayed input bounds. It does not give an entropy estimate conditional on one observed pair.

\begin{lemma}[Clock and tree identities]\label{lem:tree}
Let $Q_x$ have the multiplied edge rates before the clocks are changed, and write $\pi^x$ for its stationary law. Set $Z=\sum_i\pi_i z_i$ and $Z_x=\sum_i\pi_i^x z_i$. Then
\begin{equation}\label{eq:law}
       p=\frac{\pi_a}{Z},\qquad q=\frac{\pi^x_a}{Z_x},\qquad
       \rho\le\frac{\pi_a^x}{\pi_a}\le\rho^{-1},\qquad
       \rho\le\frac{q}{p}\le\rho^{-1}.
\end{equation}
\end{lemma}
\begin{proof}
For any row generator $K$ with stationary column $\mu$, the clocked generator is $\operatorname{diag}(z)^{-1}K$. Its stationary weights are $\mu_i z_i$ since its transpose kills $\operatorname{diag}(z)\mu$. This gives the first two identities, using $z_a=1$.

By the Markov chain tree formula the stationary weight rooted at $i$ is the sum of products of directional rates over spanning trees oriented toward $i$. For a multigraph this follows from the ordinary cofactor formula by expanding each aggregate rate into its channel terms. A physical spanning tree contains at most $c$ channels of $C$: these channels form an acyclic subset of $(V,C)$, and a maximal such subset has $c$ edges. Thus each positive rooted product, and each sum of these products, is multiplied by a factor between $(1-\eta)^c$ and $(1+\eta)^c$. Normalizing divides one such factor by another. This proves the third bound. Apply the same argument with the first generator in~\eqref{eq:protocol} as baseline. The second generator differs by exactly the same symmetric multipliers, which gives the fourth bound without paying for the range of the clocks a second time.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:signal}]
If every channel balances, symmetric scaling preserves the cancellation on each channel at weights $\pi$, so $\pi^x=\pi$ for every $x$. Equation~\eqref{eq:law} gives $p=q$ for every common clock setting.

Under the alternative fix before the draws a channel $e_*\in C$ with $|j_{e_*}|\ge J_0$ and one of its endpoints $u$. Write $h=Q_x\trans\pi$. Adding the action of each changed edge to $Q\trans\pi=0$ gives
\[
         h=-\eta\sum_{e\in C}V_e j_e B_e.
\]
At row $u$, conditional on all other edge draws, $h_u$ is affine in $V_{e_*}$ with slope of magnitude at least $\eta J_0$. A uniform variable on an interval of length $2d$ lies within $s$ of zero with probability at most $\min(1,s/d)$. Consequently
\begin{equation}\label{eq:residual}
      Y=\frac{|h_u|}{\eta J_0}
      \quad\text{satisfies}\quad \Prb(Y\le y)\le \min(1,y),\quad y\ge0.
\end{equation}
The choice of the endpoint need not be implemented by the experimentalist.

For fixed $x$ remove the stationary component of $\pi$ by anchoring at the reporter:
\[
            w=\pi-\frac{\pi_a}{\pi_a^x}\pi^x,\qquad
            w_a=0,\qquad Q_x\trans w=h .
\]
There is no reason for the components of $w$ to sum to zero. The absolute row sum in row $u$ of $Q_x\trans$ is its incoming-plus-outgoing rate at $u$. Hence
\[
         \norm{w}_\infty\ge\frac{|h_u|}{(1+\eta)\Gamma}.
\]
If $Y>0$, choose a hidden index $i$ where $|w_i|=\norm{w}_\infty$. It may depend on $x$ since no clock draw has yet been conditioned on. The algebraic identity
\begin{equation}\label{eq:anchor}
            R_s=\frac{\pi^x_a}{\pi_a}\frac{w\cdot z}{Z_x}
\end{equation}
follows by subtracting 1 from $q/p$. In particular $|R_s|\le Lt$ implies $|w\cdot z|\le Lt z_+/\rho$. At fixed $x$ and all clock draws except $S_i$, the latter scalar product is affine uniform with half-width $B_i|w_i|\ge b\norm{w}_\infty$. Therefore
\[
                 \Prb(|R_s|\le Lt\mid x)\le\min(1,t/Y).
\]
We use the value 1 when $Y=0$. No independence between the residual and the norm of the anchored vector has been assumed. Integrating this bound over $x$, then writing the expectation as a tail integral and using~\eqref{eq:residual}, gives
\[
  \E\min(1,t/Y)=\int_0^1\Prb(Y\le t/v)\,dv
      \le t+\int_t^1(t/v)\,dv .
\]
Endpoint conventions under the integral do not affect its value. This proves~\eqref{eq:tail}.
\end{proof}
\section{Which channels must be available?}\label{sec:forest}
\begin{theorem}[Forest criterion]\label{th:forest}
For the common-clock protocol on a fixed graph with a fixed reporter, the following are equivalent:
\begin{enumerate}
\item The unavailable multigraph $(V,U)$ is a forest.
\item For each positive baseline rate assignment that fails channel-resolved balance, the continuous two-setting experiment has $p\ne q$ almost surely.
\item For each such assignment there are positive clock factors and positive symmetric multipliers on $C$ for which $p\ne q$.
\end{enumerate}
The least possible size of $C$ for this guarantee is $r$. Placement matters: a set of $r$ channels suffices exactly when its complement is a spanning tree. This counts individually addressable channels, with the $n-1$ hidden-state clocks supplied. It is not a lower bound on other, coupled control designs.
\end{theorem}
\begin{proof}
Stationarity says $Bj=0$ for the full incidence matrix. If $j$ vanishes on $C$, it is a divergence-free flow on $U$. On a forest the edge at any leaf carries zero flow, as follows from conservation at that leaf. Deleting this edge and iterating gives $j=0$. Thus when $U$ is a forest, failure of the null yields a nonzero available current. For this fixed assignment take its magnitude for $J_0$ in Theorem~\ref{th:signal}, without needing to know it to carry out the draws. Letting $t$ decrease to zero gives (2). Statement (2) implies (3).

If $U$ contains a cycle, orient it consistently. Choose any positive probability vector $\pi$ and set baseline forward and reverse fluxes to 1 on every channel away from the cycle. On the oriented cycle set the pair to $1+s,1-s$ in the cycle direction, for some $0<s<1$. This includes a two-channel cycle by giving its parallel channels opposite cycle orientations. The net flow is conservative at every vertex. Dividing each directional flux by its source weight gives positive rates with the chosen stationary law and a nonzero current. Every available channel is separately balanced. Thus multiplying any collection of available channels symmetrically preserves $\pi$ as the stationary law, regardless of the multipliers. Both clocked configurations have the same weights $\pi_i z_i$ for \emph{every} $z$. Even the balanced assignment obtained by setting $s=0$ gives identical stationary measurements under all of these controls. This contradicts (3).

Every forest has at most $n-1$ edges. Necessity therefore gives $|C|\ge |E|-(n-1)=r$. At equality, $U$ must be a forest with $n-1$ edges, hence a spanning tree. Every spanning tree gives such a placement by taking its complement. For $r=0$ there is no unbalanced assignment and the assertion is vacuous.
\end{proof}

\clearpage
\begin{figure}[!htbp]
\centering\includegraphics[width=\linewidth]{figures/forest-or-cycle.pdf}
\caption{Actuator placement on the same schematic multigraph ($n=3$, $|E|=4$, $r=2$). Dashed channels are available ($C$); solid ones are unavailable ($U$). A: the two parallel channels are controlled and $U$ is a tree. B: the same count of controls leaves a parallel cycle in $U$. A circulating current confined to that cycle can evade every pair of readings. The available incidence rank $c$ differs between the placements; $r$ does not.}
\label{fig:forest}
\end{figure}

\begin{prop}[Entropy separation]\label{prop:entropy}
Suppose $U$ is a forest, all directional rates lie in $[\kappa,K]$ with $0<\kappa<K$, and $r\ge1$. The assumption $\sig\ge\sigma_0>0$ in~\eqref{eq:flows} implies~\eqref{eq:alternative} with
\begin{equation}\label{eq:entropy}
                  J_0=\frac{\sigma_0}{nr\log(K/\kappa)} .
\end{equation}
If each vertex meets at most $d$ channels, one may take $\Gamma=2dK$.
\end{prop}
\begin{proof}
Extend $U$ to a spanning tree $T$. For every channel $g\notin T$ orient the fundamental cycle so it follows $g$ in its chosen orientation. Subtracting from $j$ the fundamental cycle vector for $g$ multiplied by $j_g$, for all $g\notin T$, leaves a conservative flow supported on $T$. The leaf argument above forces this remainder to vanish. In the pairing of $j$ with the log flux ratios in~\eqref{eq:flows}, the vertex terms $\log\pi_i-\log\pi_j$ telescope on each cycle. The remaining affinity $F_g$ is a signed sum of log forward/backward rate ratios. A fundamental cycle has length at most $n$ and each log ratio has magnitude at most $\log(K/\kappa)$. All $r$ non-tree edges lie in $C$. Thus
\[
         \sig=\sum_{g\notin T}j_gF_g
            \le nr\log(K/\kappa)\max_{e\in C}|j_e|.
\]
The degree bound follows by counting both directions of each incident channel. If $K=\kappa$, all channel rates coincide and a positive-entropy alternative is empty.
\end{proof}

\section{Confidence, finite settings and a sharp example}\label{sec:sharp}
\begin{cor}[Choice of signal threshold]\label{cor:threshold}
Fix $0<\alpha<1$. For continuous uniform controls set
\[
          t_\alpha=\frac{\alpha}{2\log(e/\alpha)} .
\]
Under the current alternative, $|R_s|> L t_\alpha$ outside an event of probability at most $\alpha$. With $\eta=1/(2c)$ a simpler threshold is
\begin{equation}\label{eq:threshold}
       D_{\rm cont}=\frac{\alpha b J_0}
            {24 c\Gamma z_+\log(e/\alpha)} .
\end{equation}
If instead each normalized edge and clock draw is independent and uniform on the $M\ge2$ equally spaced points of $[-1,1]$, then for every $0<t\le1$,
\begin{equation}\label{eq:grid}
      \Prb(|R_s|\le Lt)\le t[1+\log(1/t)]+\frac{2}{M}.
\end{equation}
For $M\ge\lceil4/\alpha\rceil$ and $\eta=1/(2c)$ the same confidence holds with
\begin{equation}\label{eq:gridD}
      D_{\rm grid}=\frac{\alpha b J_0}
          {48 c\Gamma z_+\log(2e/\alpha)} .
\end{equation}
\end{cor}
\begin{proof}
For $A=\log(e/\alpha)\ge1$ one has $\log(2A)\le A$, so $t_\alpha[1+\log(1/t_\alpha)]\le\alpha$. With $\eta=1/(2c)$, Bernoulli's inequality gives $(1-\eta)^c\ge1/2$, and $(1+\eta)^c\le e^{1/2}<2$. Thus $\rho\ge1/4$ and $1+\eta\le3/2$, giving~\eqref{eq:threshold}.

For a uniform grid draw $S$, an interval of length $2s/d$ contains at most $1+(M-1)s/d$ grid points. Thus for an affine expression in $S$ of slope magnitude $d>0$ the small-interval bound increases by at most $1/M$. In the proof of Theorem~\ref{th:signal}, the edge step now gives $\Prb(Y\le y)\le\min(1,y+1/M)$, and the clock step gives at most $\min(1,t/Y)+1/M$, also valid at $Y=0$. Integrating the first bound and adding the second increment proves~\eqref{eq:grid}. Apply the continuous choice of $t$ with $\alpha/2$ in place of $\alpha$ and allocate the remaining $\alpha/2$ to $2/M$.
\end{proof}

Each actuator has its own $M$ grid levels. The joint grid is their Cartesian product, not a set of $M$ joint settings. Its edge spacing is $2\eta/(M-1)$. An alternative at fixed resolution uses eight grid levels and $\eta=1/(2c)$. In the proof of Theorem~\ref{th:signal}, the event $Y\le1/8$ has probability at most $1/4$. Conditional on $Y>1/8$, a contrast of at most $L/64$ also has probability at most $1/4$. Thus the per-pair failure probability is at most $1/2$ for the smaller threshold $bJ_0/(768c\Gamma z_+)$. With $k$ independent pairs and rejection on any detection the randomization failure is at most $2^{-k}$. This holds the actuator resolution and the signal threshold fixed at the cost of $2k$ configurations. Observation errors must also be budgeted across the pairs.

\begin{prop}[Sharp order for the independent uniforms]\label{prop:sharp}
There is a positive three-state chain on a simple graph whose unavailable channels form a forest and for which, at fixed positive actuator ranges, $\Prb(|R_s|\le\varepsilon)$ has order $\varepsilon\log(1/\varepsilon)$ as $\varepsilon\downarrow0$.
\end{prop}
\begin{proof}
Take reporter 0 and orient $01,02,12$ in increasing order with respective forward and reverse rate pairs $(3,2),(1,2),(3,2)$. Only $12$ is available. The baseline stationary law is uniform. Its available current is $1/3$ and $\sig=(1/3)\log(9/2)$. Scaling $12$ by $x$ gives
\[
 Q_x=\begin{pmatrix}-4&3&1\\2&-2-3x&3x\\2&2x&-2-2x\end{pmatrix},
 \qquad
 \pi^x=\frac{1}{3(2+5x)}
   \begin{pmatrix}2+5x\\3+4x\\1+6x\end{pmatrix}.
\]
The vector sums to one and direct multiplication gives $Q_x\trans\pi^x=0$. In particular $\pi^x_0$ is always $1/3$. The two readings with common clock $z=(1,z_1,z_2)$ obey
\begin{equation}\label{eq:product}
 R_s=\frac{(x-1)(z_1-z_2)}
             {(2+5x)+(3+4x)z_1+(1+6x)z_2}.
\end{equation}
Indeed $p=1/(1+z_1+z_2)$ and the numerator after forming $q/p-1$ follows by subtraction.

Choose $0<\eta,b<1$ fixed and use independent uniform $V,S_1,S_2$ on $[-1,1]$, with $x=1+\eta V$ and $z_i=1+bS_i$. Write $T=(S_1-S_2)/2$. Its density on $[-1,1]$ is $1-|t|$, so for $0<t\le1$ one has the \emph{exact} product law
\[
   F(t)=\Prb(|VT|\le t)
       =\int_0^t2(1-u)\,du+\int_t^1 2(1-u)\frac{t}{u}\,du
       =t^2-2t\log t .
\]
The denominator in~\eqref{eq:product} is positive. Since $(3+4x)+(1+6x)=2(2+5x)$, it lies between
\[
       d_-=[2+5(1-\eta)](3-2b),\qquad
       d_+=[2+5(1+\eta)](3+2b).
\]
The numerator is $2\eta bVT$. Hence for $\varepsilon d_+/(2\eta b)\le1$,
\[
 F\!\left(\frac{\varepsilon d_-}{2\eta b}\right)
 \le\Prb(|R_s|\le\varepsilon)
 \le F\!\left(\frac{\varepsilon d_+}{2\eta b}\right).
\]
Both sides have the asserted order. The denominator need not be independent of the numerator.
\end{proof}

Figure~\ref{fig:tail} compares the continuous numerator law with exact grid counts for the contrast. Neither the numerator CDF nor the bound~\eqref{eq:tail} is the CDF of $|R_s|$. This example excludes a uniform linear small-ball bound for this protocol, not for different control distributions, displaced clock intervals, or more settings.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/tail-and-grid.pdf}
\caption{Two different events in the three-state example. A: for continuous uniforms, $F(t)/t=t-2\log t$ grows as $t$ decreases. Here $F$ is the CDF of the absolute \emph{normalized numerator} $|VT|$, not of $|R_s|$. B: exact counts of the \emph{actual contrast} among all $M^3$ equally likely triples at $\eta=b=1/4$, $J_0=1/3$, $\Gamma=10$, $c=1$, $z_+=5/4$ and $L=1/1250$. At the plotted threshold $L/32=1/40000$, all counted triples have $R_s=0$: $S_1=S_2$, or $V=0$ when $M$ is odd. The bars are example probabilities, not the grid bound~\eqref{eq:grid}.}
\label{fig:tail}
\end{figure}

\section{Reading the reporter with finitely many observations}\label{sec:sampling}
Detecting a relative signal requires enough visits to the reporter. For one pair, let $D>0$ be a threshold with randomization failure at most $\alpha$ under the separated alternative. Put $D_0=\min(D,1/4)$ and take a known floor $0<p_*\le\pi_a$. Directional rates in $[\kappa,K]$ give the choice
\begin{equation}\label{eq:floor}
        p_*=\frac{1}{1+(n-1)(K/\kappa)^{n-1}} .
\end{equation}
Rerooting a physical spanning tree from $a$ to any other state reverses at most $n-1$ rates; its weight increases by at most $(K/\kappa)^{n-1}$. Sum over trees and then roots to obtain~\eqref{eq:floor}. Here all physical edges count, not just the available ones.

\begin{prop}[Stationary snapshots]\label{prop:samples}
Let $0<\delta<1$, $H=1/\rho$ and $\tau=D_0/(16H)$. With
\begin{equation}\label{eq:budget}
 N\ge \left\lceil\frac{3 z_+}{\rho p_*\tau^2}\log\frac4\delta\right\rceil
\end{equation}
independent stationary Bernoulli observations per setting conditional on its controls, form sample means $\widehat p,\widehat q$. If $\widehat p=0$, use a fixed decision chosen in advance. Otherwise reject if $|\widehat q/\widehat p-1|>D_0/2$. False rejection has probability at most $\delta$ for any balanced assignment with the stated floor; false acceptance has probability at most $\alpha+\delta$ under the separated alternative.
\end{prop}
\begin{proof}
By Lemma~\ref{lem:tree}, $p\ge p_*/z_+$ and $q\ge\rho p_*/z_+$. Conditional on the controls, the multiplicative Bernoulli Chernoff bound for a mean of success probability $v$ bounds relative error exceeding $\tau$ by $2\exp(-Nv\tau^2/3)$. A union bound gives simultaneous relative errors at most $\tau$ except with probability $\delta$. On this event $\widehat p>0$, and
\[
 \left|\frac{\widehat q}{\widehat p}-\frac q p\right|
    \le H\frac{2\tau}{1-\tau}\le4H\tau=\frac{D_0}{4}.
\]
Under the null the ratio is 1. Under the alternative its distance from 1 exceeds $D_0$ except on the control failure event. The decision threshold separates both cases.
\end{proof}

\paragraph{Static implementation errors.}
Suppose every actual directional rate in either setting differs from its target in~\eqref{eq:protocol} by a factor in $[e^{-\nu},e^\nu]$. The errors may depend on the draw and direction but must stay fixed within each setting and preserve the resolved support. Put $s=n-1$. Each rooted tree has $s$ factors, so the actual stationary probability of any state divided by the target probability belongs to $[e^{-2s\nu},e^{2s\nu}]$, by the same sum and normalization argument as in Lemma~\ref{lem:tree}. The actual ratio $\widetilde q/\widetilde p$ divided by $q/p$ thus lies between $e^{-4s\nu}$ and $e^{4s\nu}$. In particular the discrepancy of the ratios is at most $H(e^{4s\nu}-1)$. An asymmetric error can therefore produce a nonzero reading even under channel balance.

If $H(e^{4s\nu}-1)\le D_0/8$, take $H'=He^{4s\nu}$, $p_\ell=e^{-2s\nu}\rho p_*/z_+$ and $\tau'=D_0/(32H')$. Using at least $\lceil3\log(4/\delta)/(p_\ell(\tau')^2)\rceil$ independent stationary readings per setting gives observation error on the ratio at most $4H'\tau'=D_0/8$ except with probability $\delta$. The total discrepancy from the ideal ratio is then at most $D_0/4$, so the same decision and errors as in Proposition~\ref{prop:samples} apply. The tolerance is a requirement on the apparatus, not a consequence of randomizing it.

\paragraph{From snapshots to waiting time.}
For completeness, rate bounds give a conservative way to supply the independence ideal in Proposition~\ref{prop:samples} up to a specified additional error. Suppose each state meets at most $d$ resolved channels and every baseline directional rate is in $[\kappa,K]$. Allow the static errors just described, with $\nu=0$ for ideal implementation. At either setting uniformize with
\[
 \lambda=\frac{4dK e^\nu}{z_-},\qquad
 h_0=\frac{(1-\eta)\kappa z_- e^{-2\nu}}{4dKz_+},\qquad
 t_0=\frac{s}{\lambda}.
\]
Since $1+\eta<2$, the holding probability of every row of the uniformized matrix is at least $1/2$, and every positive off-diagonal probability is at least $h_0$. Since $h_0\le1/2$, the same lower bound holds for padding steps. From each starting state take a simple path to a fixed root and pad it to exactly $s$ steps with holds. The event that a rate-$\lambda$ Poisson clock ticks exactly $s$ times by $t_0$ and the chain follows this path has probability at least
\[
                 \gamma=e^{-s}\frac{(s h_0)^s}{s!}>0.
\]
Every row of the transition kernel at $t_0$ therefore dominates $\gamma$ times the point mass at this root. Removing the common mass proves contraction in total variation by at most $1-\gamma$ per block. For $m=2N$ readings and $0<\delta_{\rm mix}<1$, wait
\[
 t_0\left\lceil\frac{\log(m/\delta_{\rm mix})}{-\log(1-\gamma)}\right\rceil
\]
before each reading, including the first after setting a control. Whatever latent state the preceding observations leave, the next state law differs from stationarity by at most $\delta_{\rm mix}/m$. Coupling sequentially to independent stationary draws makes the joint error at most $\delta_{\rm mix}$. Add this quantity to both testing errors. Multiplying the displayed time by $m$ counts total waiting time, exclusive of setup and readout.

\paragraph{Interpretation.}
What is compressed is the number of stationary configurations. The experiment still uses individually addressable hidden states and designated physical channels, calibrated bounds, a specified separation, and $2N$ observations. The universal floor~\eqref{eq:floor} and the mixing bound can be extremely small. No assertion about cheap acquisition, minimax sample complexity, aggregate reversibility or the order of detection with edge controls alone follows.

\paragraph{Sources of the signal bound.}
An exact identity of Khodabandehlou, Maes and Neto\v{c}n\'y~\cite[Eq.~(III.1) of the preprint]{KMN} expresses a stationary population change under finite multichannel perturbations through differences of mean first-passage times. Hunter's discrete-time identity~\cite[Thms.~3.1--3.2]{Hunter} applies to the same comparison after uniformizing both generators at a common rate. For a single symmetric barrier, Bao and Liang~\cite[Eq.~(2b) and Suppl.~VIII]{BL} show why a reporter with equal hitting times from the two endpoints can miss a channel current; see also their multi-rate formula~\cite[Eq.~(16)]{BLmulti}. For stationary weights normalized at one state and their multiplicative stability under rate errors, see O'Cinneide~\cite[Lemma~1 and Thm.~1]{OC}.

The logarithmic profile is also known. Abakumov, Friedland and Yomdin~\cite[Lemmas~3.3--3.5 and proof of Lemma~3.9]{AFY} give the exact two-uniform product profile, its integral recursion, and the conditional slice along a coordinate of largest coefficient. Here the profile bounds the probability of a small contrast; it is not the distribution of the contrast. The step specific to Theorem~\ref{th:signal} is to use a baseline channel current to bound the slope in a hidden clock, then read that clock through the normalization of a single prespecified reporter. Matching the clocks across the two settings makes that comparison possible without knowing the hitting times.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\begingroup\small\raggedright
\endgroup

\begin{thebibliography}{99}
\setlength{\itemsep}{.25\baselineskip}
\bibitem{OGH} J. A. Owen, T. R. Gingrich and J. M. Horowitz,
Universal thermodynamic bounds on nonequilibrium response with biochemical applications,
\emph{Phys. Rev. X} \textbf{10} (2020), 011066.
\href{https://doi.org/10.1103/PhysRevX.10.011066}{doi:10.1103/PhysRevX.10.011066}.
\bibitem{BL} R. Bao and S. Liang,
Nonlinear response identities and bounds for nonequilibrium steady states,
\href{https://arxiv.org/abs/2412.19602v6}{arXiv:2412.19602v6} (2026).
\bibitem{BLmulti} R. Bao and S. Liang,
Exact first-passage time response theory from steady-state response,
\href{https://arxiv.org/abs/2608.11202v1}{arXiv:2608.11202v1} (2026).
\bibitem{Schnak} J. Schnakenberg, Network theory of microscopic and macroscopic behavior of master equation systems,
\emph{Rev. Mod. Phys.} \textbf{48} (1976), 571--585.
\href{https://doi.org/10.1103/RevModPhys.48.571}{doi:10.1103/RevModPhys.48.571}.
\bibitem{FKV} E. Franco, B. Kepka and J. J. L. Vel\'azquez,
Characterizing the detailed balance property by means of measurements,
\emph{Arch. Ration. Mech. Anal.} \textbf{250} (2026), 25.
\href{https://doi.org/10.1007/s00205-026-02183-7}{doi:10.1007/s00205-026-02183-7}.
\bibitem{spokes} M. Gladden,
Hidden cycle affinities from one stationary sensor: finite interventions, realizability, and kinetic limits,
\href{https://hexagonmath.org/2612.03861v2}{Hexagon 2612.03861v2} (2026).
\bibitem{continuum} M. Gladden,
Force identification from scalar mobility responses of one binary reporter,
\href{https://hexagonmath.org/2612.07091v1}{Hexagon 2612.07091v1} (2026).
\bibitem{field} M. Gladden,
Blind barrier spectroscopy and the cost of detecting hidden dissipation,
\href{https://hexagonmath.org/2612.11865v1}{Hexagon 2612.11865v1} (2026).
\bibitem{KMN} F. Khodabandehlou, C. Maes and K. Neto\v{c}n\'y,
Affine relationships between steady currents,
\emph{J. Phys. A: Math. Theor.} \textbf{58} (2025), 155002.
\href{https://arxiv.org/abs/2412.05019v2}{arXiv:2412.05019v2}.
\bibitem{Hunter} J. J. Hunter,
Stationary distributions and mean first passage times of perturbed Markov chains,
\href{https://mro.massey.ac.nz/items/24f9588c-54de-4509-838f-2c4d44212329}{\emph{Res. Lett. Inf. Math. Sci.} \textbf{3} (2002), 85--98}.
\bibitem{OC} C. A. O'Cinneide,
Entrywise perturbation theory and error analysis for Markov chains,
\emph{Numer. Math.} \textbf{65} (1993), 109--120.
\bibitem{AFY} E. Abakumov, O. Friedland and Y. Yomdin,
Product-profile anti-concentration for block-structured multi-affine polynomials,
\href{https://arxiv.org/abs/2609.19473v1}{arXiv:2609.19473v1} (2026).
\end{thebibliography}
\end{document}